%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Exact threshold for nested colourings of gcd-Omega graphs},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C15, 11A05, 11B75},
  pdfkeywords={gcd-Omega graphs, nested colourings, mu-colouring, prefix-optimal colouring, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\lpf}{\operatorname{lpf}}
\newcommand{\limk}{\operatorname{lim}}

\input{numbers.gen.tex}

\title[Exact threshold for nested colourings...]{Exact threshold for nested colourings of $\gcd$-$\Omega$ graphs}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\subjclass[2020]{05C15, 11A05, 11B75}
\keywords{gcd-Omega graphs, nested colourings, mu-colouring, prefix-optimal colouring, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/gcd-omega-graph-nested-colourings-threshold}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $G_N^{(k)}$ have vertices $\{1,\dots,N\}$ and edges $\{x,y\}$ with $\Omega(\gcd(x,y))=k$, and set $\lim_k(x):=\pi(\lfloor x/2^k \rfloor)$. A proper colouring of $G_N^{(k)}$ is \emph{prefix-nested} if every $\{1,\dots,n\}$ uses at most $\lim_k(n)+1$ colours, and \emph{list-nested} if $c(x)\le\lim_k(x)$ on $\{1,\dots,N\}$. At $k=0$, $c_0(1)=0$, $c_0(x)=\pi(\operatorname{lpf}(x))$ is list-nested on $G_N^{(0)}$ ($N\ge 1$), is proper on $G_n^{(0)}$, and uses at most $m$ colours if $G_n^{(0)}$ is $m$-colourable. For $k,N\ge 1$, $G_N^{(k)}$ has a list-nested colouring if and only if $N<35\cdot 2^k$, and has a prefix-nested colouring if and only if $N<35\cdot 2^k$; hence no colouring of $\mathbb{Z}_{\ge 1}$ proper on every $G_n^{(k)}$ uses at most $m$ colours whenever $G_n^{(k)}$ is $m$-colourable. Non-existence dilates a $17$-vertex obstruction in $G_{70}^{(1)}$; existence follows from pure-kernel $k=8$ certificates ($G_{8959}^{(8)}$, $G_{8960}^{(8)}$) restricted for $k\le7$ and lifted for $k\ge9$ ($35\cdot 2^k<3^k$). All 5 of 5 main and 16 supporting theorems are verified in the Lean~4~kernel. Companion result page: \url{https://mathdiscoveries.org/results/gcd-omega-graph-nested-colourings-threshold}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

For the classical coprime graph $G_N^{(0)}$ on $\{1,\dots,N\}$ (distinct $x,y$ adjacent when $\gcd(x,y)=1$), Mutharasu, Mohamed Rilwan, Angel Jebitha, and Tamizh Chelvam~\cite{mutharasu2014} (Theorems~3.1--3.2) showed that $\omega(G_N^{(0)})=\chi(G_N^{(0)})=\pi(N)+1$ by assigning $0$ to vertex~$1$ and $\pi(\lpf(x))$ to $x\ge 2$ (compare~\cite{du2026}, Section~8). Because that rule depends on $x$ alone, a single colouring is optimal on every initial segment $\{1,\dots,n\}$ simultaneously. In the natural multiplicative hierarchy of $\gcd$-$\Omega$ graphs $G_N^{(k)}$, this infinite prefix-optimality fails for every $k\ge 1$ at the exact sharp threshold $N=\val{thresh_coeff}\cdot 2^k$.

\begin{definition}[$\gcd$-$\Omega$ graphs, deadlines, and nested colourings]\label{def:main}
Let $\Omega(x)$ count prime factors of $x\ge 1$ with multiplicity ($\Omega(1)=0$), let $\pi(u)=|\{p\le u: p\text{ prime}\}|$, and let $\lpf(x)$ denote the least prime factor of $x\ge 2$. For integers $k\ge 0$ and $N\ge 1$:
\begin{enumerate}
  \item $G_N^{(k)}$ has vertices $\{1,\dots,N\}$, with distinct $x,y$ adjacent if and only if $\Omega(\gcd(x,y))=k$. Its \emph{active set} is $A_N^{(k)}:=\{x\le N : \Omega(x)\ge k\}$.
  \item The \emph{deadline} of $x\ge 1$ at level $k$ is $\limk_k(x):=\pi(\lfloor x/2^k\rfloor)$.
  \item A proper colouring $c:\{1,\dots,N\}\to\mathbb{N}$ of $G_N^{(k)}$ is \emph{prefix-nested} if $|c(\{1,\dots,n\})|\le \limk_k(n)+1$ for all $1\le n\le N$, and \emph{list-nested} if $c(x)\le \limk_k(x)$ for all $1\le x\le N$.
\end{enumerate}
\end{definition}

In the language of vertex-bounded graph colouring ($\mu$-colouring~\cite{bfo2012,gama2018}), a list-nested colouring is a $\mu$-colouring with $\mu(x)=\limk_k(x)+1$; by contrast, Cook~\cite{cook2013} uses ``nested colouring'' for linear ordering of colour classes by neighbourhood inclusion. By Proposition~\ref{prop:equiv}, list-nested and prefix-nested existence coincide, so we refer simply to a \emph{nested colouring}.

\begin{highlightbox}
\begin{theorem}[Coprime base case $k=0$]\label{thm:k0}
For $k=0$, $c_0(1)=0$ and $c_0(x)=\pi(\lpf(x))$ ($x\ge 2$) is list-nested on $G_N^{(0)}$ for every $N\ge 1$ (\texttt{colour\penalty5000{}Zero\_\allowbreak{}is\penalty5000{}Nested}).
\end{theorem}

\begin{theorem}[Exact list-nested threshold for $k\ge 1$]\label{thm:threshold}
For all integers $k\ge 1$ and $N\ge 1$, $G_N^{(k)}$ admits a list-nested colouring if and only if $N<\val{thresh_coeff}\cdot 2^k$ (\texttt{exists\_\allowbreak{}is\penalty5000{}Nested\_\allowbreak{}iff}).
\end{theorem}

\begin{corollary}[Exact prefix-nested threshold for $k\ge 1$]\label{cor:threshold-prefix}
For all integers $k\ge 1$ and $N\ge 1$, $G_N^{(k)}$ admits a prefix-nested colouring if and only if $N<\val{thresh_coeff}\cdot 2^k$ (\texttt{exists\_\allowbreak{}is\penalty5000{}Nested\penalty5000{}Prefix\_\allowbreak{}iff}).
\end{corollary}
\end{highlightbox}

\begin{corollary}[No online optimal colouring for $k\ge 1$]\label{cor:no-online}
For every integer $k\ge 1$, no map $c:\mathbb{Z}_{\ge 1}\to\mathbb{N}$ has the property that for every $n\ge 1$, $c$ is proper on $G_n^{(k)}$ and uses at most $m$ colours on $\{1,\dots,n\}$ whenever $G_n^{(k)}$ is $m$-colourable (\texttt{no\_\-online\_\-optimal\_\-colouring}).
\end{corollary}

\begin{corollary}[Online optimality at $k=0$]\label{cor:k0-online}
For every $n\ge 1$, $c_0$ is a proper colouring of $G_n^{(0)}$ using at most $m$ colours on $\{1,\dots,n\}$ whenever $G_n^{(0)}$ is $m$-colourable (\texttt{colourZero\_\-online\_\-optimal}).
\end{corollary}

Taking $m=\chi(G_n^{(0)})$ shows that $c_0$ attains $\chi(G_n^{(0)})=\pi(n)+1$ on every prefix $\{1,\dots,n\}$, while for $k\ge 1$ no colouring of $\mathbb{Z}_{\ge 1}$ is prefix-optimal. Corollary~\ref{cor:no-online} is proved self-containedly by restricting and lifting the \val{chi_thresh}-colouring of Proposition~\ref{prop:cert8-proper} via Lemmas~\ref{lem:dilation} and~\ref{lem:halving-proper} (pairing with Proposition~\ref{prop:clique} gives $\chi(G_{\val{thresh_coeff}\cdot 2^k}^{(k)})=\val{chi_thresh}$). Table~\ref{tab:stabilization} and Figure~\ref{fig:arch} summarize the stabilization geometry and formal architecture. First, Section~2 proves equivalence, monotonicity, clique bounds, and the $k=0$ case. Second, Section~3 constructs and dilates the \val{obs_size}-vertex obstruction. Third, Section~4 transfers the $k=\val{k_cert}$ certificates across all $k\ge 1$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.86\linewidth]{figures/discovery_architecture.png}
  \caption{Proof and pure-kernel Lean~4 architecture of \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold}. All \valratio{all_lean} theorems in \texttt{Challenge.lean} (\val{lean_main} main, \val{lean_support} supporting), \val{sanity_total} sanity checks (\val{sanity_nonvac} non-vacuity, \val{sanity_def_tests} definition tests comprising \val{sanity_pos} affirmative and \val{sanity_neg} negative), \val{lean_footguns} type-trap audits, and both $k=\val{k_cert}$ certificates compile under standard axioms with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}.}
  \label{fig:arch}
\end{figure}

\begin{table}[htbp]
  \centering
  \caption{Active subgraphs of $G_{\val{thresh_coeff}\cdot 2^k-1}^{(k)}$ and $G_{\val{thresh_coeff}\cdot 2^k}^{(k)}$ across $k=1,\dots,\val{k_cross}$. At $k=\val{k_cert}$, $3^{\val{k_cert}}=\val{p3_k8}$ is the sole odd active vertex and is isolated ($2\cdot \val{p3_k8}=\val{twice_p3_k8}>\val{thresh_k8}$); for $k\ge \val{k_cross}$, odd active vertices vanish and the active graph freezes.}
  \label{tab:stabilization}
  \footnotesize
  \setlength{\tabcolsep}{3.5pt}
  \begin{tabular}{@{}rrrrrrrrrl@{}}
    \toprule
    $k$ & $\val{thresh_coeff}\cdot 2^k-1$ & $\val{thresh_coeff}\cdot 2^k$ & $3^k$ & $|A_{N_-}^{(k)}|$ & Odd & $|E_{N_-}^{(k)}|$ & $|A_{N_0}^{(k)}|$ & $|E_{N_0}^{(k)}|$ & Mechanism ($N_-=\val{thresh_coeff}\cdot 2^k-1$, $N_0=\val{thresh_coeff}\cdot 2^k$) \\
    \midrule
\valtable{tab_stabilization}
    \bottomrule
  \end{tabular}
\end{table}

\section{Foundations and the Coprime Base Case}

Every vertex $x\le N$ with $\Omega(x)<k$ is isolated in $G_N^{(k)}$, because $\gcd(x,y)\mid x$ implies $\Omega(\gcd(x,y))\le\Omega(x)<k$. The structural propositions below govern prefix behaviour and the $k=0$ case.

\begin{proposition}[List-nested implies prefix-nested]\label{prop:list-to-prefix}
If $c$ is list-nested on $G_N^{(k)}$, then $c$ is prefix-nested on $G_N^{(k)}$ (\texttt{isNestedPrefix\_\-of\_\-isNested}).
\end{proposition}

\begin{proposition}[Equivalence of list-nested and prefix-nested]\label{prop:equiv}
For all $k,N\ge 0$, $G_N^{(k)}$ admits a list-nested colouring if and only if it admits a prefix-nested colouring (\texttt{exists\_\-isNested\_\-iff\_\-exists\_\-isNestedPrefix}).
\end{proposition}

\begin{proposition}[Prefix monotonicity]\label{prop:mono}
If $c$ is list-nested on $G_N^{(k)}$ and $N'\le N$, then $c$ is list-nested on $G_{N'}^{(k)}$ (\texttt{is\penalty5000{}Nested\_\allowbreak{}mono}).
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:list-to-prefix}--\ref{prop:mono}]
Because $x\mapsto\lfloor x/2^k\rfloor$ and $\pi$ are nondecreasing, $\limk_k$ is nondecreasing. For Proposition~\ref{prop:list-to-prefix}, if $c$ is list-nested and $1\le x\le n\le N$, then $c(x)\le\limk_k(x)\le\limk_k(n)$, so $c(\{1,\dots,n\})\subseteq\{0,\dots,\limk_k(n)\}$ has cardinality at most $\limk_k(n)+1$. Conversely, for Proposition~\ref{prop:equiv}, let $c$ be prefix-nested, list its distinct values on $\{1,\dots,N\}$ in order of first appearance as $\gamma_1,\dots,\gamma_r$, and define $c'(x):=i-1$ when $c(x)=\gamma_i$. Relabelling preserves properness; if $c(x)=\gamma_i$, then $\gamma_1,\dots,\gamma_i\in c(\{1,\dots,x\})$, whence $i\le|c(\{1,\dots,x\})|\le\limk_k(x)+1$ and $c'(x)\le\limk_k(x)$. Proposition~\ref{prop:mono} is immediate since $\{1,\dots,N'\}\subseteq\{1,\dots,N\}$ and deadlines depend only on $k$ and $x$.
\end{proof}

\begin{proposition}[Scaled clique lower bound]\label{prop:clique}
For every $k\ge 0$ and $n\ge 2^k$, $Q_n^{(k)}:=\{2^k\}\cup\{2^k p: p\text{ prime},\,2^k p\le n\}$ lies in $\{1,\dots,n\}$, has $\Omega(\gcd(x,y))=k$ for all distinct $x,y\in Q_n^{(k)}$, and has cardinality $\pi(\lfloor n/2^k\rfloor)+1$ (\texttt{scaled\penalty5000{}Clique\_\allowbreak{}spec}).
\end{proposition}

\begin{proposition}[Sharp edgeless range]\label{prop:edgeless}
For every $k\ge 0$ and $n<2\cdot 2^k$, $G_n^{(k)}$ has no edges (\texttt{G\_eq\_bot}).
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:clique}--\ref{prop:edgeless}]
For Proposition~\ref{prop:clique}, $2^k\le n$ places every element of $Q_n^{(k)}$ in $\{1,\dots,n\}$. Distinct $a,b\in\{1\}\cup\{p\text{ prime}:2^k p\le n\}$ are coprime, so $\gcd(2^k a,2^k b)=2^k$ and $\Omega(\gcd(2^k a,2^k b))=k$; as $1$ is non-prime, $|Q_n^{(k)}|=1+\pi(\lfloor n/2^k\rfloor)$. For Proposition~\ref{prop:edgeless}, distinct $x,y\in\{1,\dots,n\}$ satisfy $2\gcd(x,y)\le\max(x,y)\le n<2\cdot 2^k$, so $\gcd(x,y)<2^k$; since $2^{\Omega(g)}\le g$ for every $g\ge 1$, this yields $\Omega(\gcd(x,y))<k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k0} and Corollary~\ref{cor:k0-online}]
At $k=0$, distinct $x,y$ are adjacent in $G_N^{(0)}$ if and only if $\gcd(x,y)=1$, and $\limk_0(x)=\pi(x)$. We have $c_0(1)=0\le\pi(1)$, while for $x\ge 2$, $\lpf(x)\le x$ yields $c_0(x)=\pi(\lpf(x))\le\pi(x)=\limk_0(x)$. Since $c_0(x)\ge 1$ for $x\ge 2$, colour~$0$ occurs only at~$1$. If $x,y\ge 2$ share $c_0(x)=c_0(y)=j$, then $\lpf(x)=\lpf(y)=p_j$ divides $\gcd(x,y)$, so $x$ and $y$ are non-adjacent. Thus $c_0$ is list-nested on $G_N^{(0)}$ for all $N\ge 1$. For Corollary~\ref{cor:k0-online}, given $n\ge 1$ and an $m$-colouring of $G_n^{(0)}$, Proposition~\ref{prop:list-to-prefix} gives $|c_0(\{1,\dots,n\})|\le \pi(n)+1$. Since $n\ge 1=2^0$, Proposition~\ref{prop:clique} yields a clique $Q_n^{(0)}$ of size $\pi(n)+1$, forcing $\pi(n)+1\le m$ and hence $|c_0(\{1,\dots,n\})|\le m$.
\end{proof}

\section{Non-Existence at the Exact Threshold}

\begin{lemma}[Forced clique]\label{lem:forced-clique}
Let $v_0,\dots,v_m$ receive pairwise distinct colours under $c:\mathbb{N}\to\mathbb{N}$ (for instance, distinct vertices of a clique under a proper colouring), and suppose $c(v_i)\le i$ for each $0\le i\le m$. Then $c(v_i)=i$ for all $0\le i\le m$ (\texttt{forced\_\allowbreak{}clique}).
\end{lemma}

\begin{proof}
By strong induction on $i$: $c(v_0)\le 0$ forces $c(v_0)=0$, and if $c(v_j)=j$ for all $j<i$, distinctness from $\{0,\dots,i-1\}$ plus $c(v_i)\le i$ forces $c(v_i)=i$.
\end{proof}

\begin{lemma}[\val{obs_size}-vertex obstruction in $G_{\val{obs_n}}^{(1)}$]\label{lem:obs70}
The graph $G_{\val{obs_n}}^{(1)}$ has no list-nested colouring (\texttt{not\_\allowbreak{}exists\_\allowbreak{}is\penalty5000{}Nested\_\allowbreak{}70}).
\end{lemma}

\begin{proof}
At $k=1$, distinct $x,y$ are adjacent if and only if $\gcd(x,y)$ is prime, and $\limk_1(x)=\pi(\lfloor x/2\rfloor)$. Suppose $c$ is list-nested on $G_{\val{obs_n}}^{(1)}$, and consider the \val{obs_size}-vertex set
\[
  S=\{2,3,4,6,9,10,14,15,21,22,26,34,38,46,58,62,70\}.
\]
\begin{enumerate}
  \item \emph{Forced $\val{obs_clique_size}$-clique.} For $a$ ranging over $1$ and the \val{obs_primes_31_count} primes $\le\val{obs_max_prime_31}$, set $v=2a$ to form $Q_{\val{obs_clique_max}}^{(1)}=\{2,4,6,10,14,22,26,34,38,46,58,62\}$. Distinct members have $\gcd=2$, and $\limk_1(2a)=\pi(a)=0,\dots,\val{obs_pi35}$ in order. Lemma~\ref{lem:forced-clique} fixes the \val{obs_clique_size} clique colours $c(2)=0, c(4)=1, c(6)=2, c(10)=3, c(14)=4, c(22)=5, c(26)=6, c(34)=7, c(38)=8, c(46)=9, c(58)=10, c(62)=11$.
  \item \emph{Vertex $3$.} $\limk_1(3)=\pi(1)=0$ forces $c(3)=0$.
  \item \emph{Vertex $9$.} $\limk_1(9)=2$, while $\gcd(9,3)=\gcd(9,6)=3$ blocks $0$ and $2$, forcing $c(9)=1$.
  \item \emph{Vertex $15$.} $\limk_1(15)=4$, while $3,9,6$ ($\gcd=3$) and $10$ ($\gcd=5$) block $\{0,1,2,3\}$, forcing $c(15)=\val{obs_c15}$.
  \item \emph{Vertex $21$.} $\limk_1(21)=4$, while $3,9,6,15$ ($\gcd=3$) and $14$ ($\gcd=7$) block $\{0,1,2,4\}$, forcing $c(21)=\val{obs_c21}$. Thus Steps~1--5 force all \val{obs_forced_count} vertices of $S\setminus\{\val{obs_n}\}$.
  \item \emph{Vertex $\val{obs_n}$.} $\limk_1(\val{obs_n})=\pi(\val{thresh_coeff})=\val{obs_pi35}$. Yet the \val{obs_q70_adj} vertices of $Q_{\val{obs_clique_max}}^{(1)}\setminus\{10,14\}$ satisfy $\gcd(\val{obs_n},v)=2$, blocking $\{0,1,2,5,\dots,11\}$; meanwhile $\gcd(\val{obs_n},15)=5$ and $\gcd(\val{obs_n},21)=7$ block $c(15)=\val{obs_c15}$ and $c(21)=\val{obs_c21}$ (bypassing the $\Omega(\gcd)=2$ non-edges $\val{obs_n}\text{--}10$ and $\val{obs_n}\text{--}14$). Thus all \val{chi_thresh} allowed colours are blocked, a contradiction (Figure~\ref{fig:obs17}, Box~1).
\end{enumerate}
\end{proof}

\begin{remark}[Inclusion-minimality of $S$]\label{rem:minimal}
Verification in \texttt{compute.py} shows every $\val{obs_del_size}$-vertex subgraph $S\setminus\{v\}$ ($v\in S$) is list-colourable under $\limk_1$.
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.86\linewidth]{figures/obstruction_17_forcing.png}
  \caption{The \val{obs_size}-vertex obstruction $S\subset G_{\val{obs_n}}^{(1)}$ of Lemma~\ref{lem:obs70}: forced clique $Q_{\val{obs_clique_max}}^{(1)}$, odd chain $3\to 9\to 15\to 21$ carrying colours \val{obs_c15} and \val{obs_c21} around the non-edges $\val{obs_n}\text{--}10$ and $\val{obs_n}\text{--}14$, and full blockade at \val{obs_n}.}
  \label{fig:obs17}
\end{figure}

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Obstruction forcing check in $G_{\val{obs_n}}^{(1)}$ (excerpt from \texttt{compute.py})\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
# Check Q62 -> odd_chain -> N_obs using dl_S, adj_S, e in compute.py
primes_31 = [p for p in range(2, 32) if is_prime(p)]
a_list = [1] + primes_31
Q62 = [2 * a for a in a_list]
odd_chain = [3 * m for m in range(1, 8, 2)]
forced_c = {v: i for i, v in enumerate(Q62)}
for v_step in odd_chain:
    avail = [
        c for c in range(dl_S[v_step] + 1)
        if not any(
            forced_c[u] == c
            for u in forced_c if u in adj_S[v_step]
        )
    ]
    e.check(f'obs_force_{v_step}', len(avail) == 1)
    forced_c[v_step] = avail[0]
avail_70 = [
    c for c in range(dl_S[N_obs] + 1)
    if not any(
        forced_c[u] == c
        for u in forced_c if u in adj_S[N_obs]
    )
]
e.check('obs_70_blocked', avail_70 == [])
\end{Verbatim}
\end{paperbox}

\begin{lemma}[Dyadic $\gcd$ and $\Omega$ scaling]\label{lem:gcd-scale}
For all $j\ge 0$ and $x,y\ge 1$, $\gcd(2^j x, 2^j y) = 2^j\gcd(x,y)$ and $\Omega(\gcd(2^j x, 2^j y)) = j + \Omega(\gcd(x,y))$ (\texttt{cardFactors\_\-gcd\_\-two\_\-pow\_\-mul}).
\end{lemma}

\begin{lemma}[Deadline shift under dyadic scaling]\label{lem:deadline-scale}
For all integers $k,j,x\ge 0$, $\limk_{k+j}(2^j x)=\limk_k(x)$ (\texttt{deadline\_\-add\_\-two\_\-pow\_\-mul}).
\end{lemma}

\begin{lemma}[Iterated dyadic dilation restriction]\label{lem:dilation}
Let $N,M,k,j\ge 0$ satisfy $2^j N\le M$. If $c$ is list-nested on $G_M^{(k+j)}$, then $x\mapsto c(2^j x)$ is list-nested on $G_N^{(k)}$. Likewise, for any $m\ge 0$, if $c$ is a proper colouring of $G_M^{(k+j)}$ taking values strictly below $m$ on $\{1,\dots,M\}$, then $x\mapsto c(2^j x)$ is a proper colouring of $G_N^{(k)}$ taking values strictly below $m$ on $\{1,\dots,N\}$ (\texttt{is\penalty5000{}Nested\_\allowbreak{}dilate}).
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:gcd-scale}--\ref{lem:dilation}]
By homogeneity of $\gcd$ over $\mathbb{N}$, $\gcd(2^j x,2^j y)=2^j\gcd(x,y)$, and complete additivity of $\Omega$ with $\Omega(2^j)=j$ yields $\Omega(\gcd(2^j x,2^j y))=j+\Omega(\gcd(x,y))$ (Lemma~\ref{lem:gcd-scale}). Cancellation of $2^j$ inside integer division gives $\lfloor (2^j x)/2^{k+j}\rfloor=\lfloor x/2^k\rfloor$, proving Lemma~\ref{lem:deadline-scale}. For Lemma~\ref{lem:dilation}, $x\in\{1,\dots,N\}$ implies $2^j x\in\{1,\dots,M\}$, and distinct $x,y$ yield distinct $2^j x,2^j y$. By Lemma~\ref{lem:gcd-scale}, $\Omega(\gcd(x,y))=k$ if and only if $\Omega(\gcd(2^j x,2^j y))=k+j$, so $x\mapsto 2^j x$ preserves edges and hence properness. Deadline bounds follow from Lemma~\ref{lem:deadline-scale}, and upper bounds $c(2^j x)<m$ follow immediately since $2^j x\in\{1,\dots,M\}$.
\end{proof}

\section{Existence Below the Threshold and the Self-Contained Corollary}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.84\linewidth]{figures/threshold_crossover_and_certs.png}
  \caption{(a) Active vertices, odd active vertices, and edge counts at $N=\val{thresh_coeff}\cdot 2^k-1$ across $k=1,\dots,\val{k_cross}$: odd active vertices hit $0$ at $k=\val{k_cross}$ ($\val{thresh_k9}<\val{p3_k9}$), stabilizing the active graph at \val{cert8_active_8959} vertices and \val{cert8_edges_8959} edges. (b) Colour-class sizes of the $k=\val{k_cert}$ certificates ($G_{\val{thresh_k8_m1}}^{(\val{k_cert})}$ nested; $G_{\val{thresh_k8}}^{(\val{k_cert})}$ \val{chi_thresh}-colourable).}
  \label{fig:crossover}
\end{figure}

Below $3^k$, odd vertices drop out of the active set entirely, enabling a recursive lift back to $k=\val{k_cert}$. Define the unguarded halving lift
\[
  \mathrm{halfLift}(c')(x):=\begin{cases}c'(x/2)&\text{if }2\mid x,\\ 0&\text{otherwise.}\end{cases}
\]

\begin{lemma}[Halving lift for list-nested colourings below $3^k$]\label{lem:halving}
Let $k\ge 1$ and $2\le N<3^k$. If $c'$ is list-nested on $G_{\lfloor N/2\rfloor}^{(k-1)}$, then $\mathrm{halfLift}(c')$ is list-nested on $G_N^{(k)}$ (\texttt{is\penalty5000{}Nested\_\allowbreak{}half\penalty5000{}Lift}).
\end{lemma}

\begin{lemma}[Halving lift for proper $m$-colourings below $3^k$]\label{lem:halving-proper}
Let $k\ge 1$, $2\le N<3^k$, and $m\ge 1$. If $c'$ is proper on $G_{\lfloor N/2\rfloor}^{(k-1)}$ with $c'(u)<m$ for all $1\le u\le\lfloor N/2\rfloor$, then $\mathrm{halfLift}(c')$ is proper on $G_N^{(k)}$ with $\mathrm{halfLift}(c')(x)<m$ for all $1\le x\le N$ (\texttt{isProperColouring\_\-halfLift}).
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:halving}--\ref{lem:halving-proper}]
Any odd integer $x\ge 1$ has all prime factors at least~$3$, so $3^{\Omega(x)}\le x$; since $N<3^k$, every odd $x\le N$ satisfies $\Omega(x)<k$ and is isolated in $G_N^{(k)}$. Every edge $xy$ of $G_N^{(k)}$ therefore joins even active vertices $x=2u$, $y=2v$, with $1\le u,v\le\lfloor N/2\rfloor$ because $x,y\ge 2$. By Lemma~\ref{lem:gcd-scale} ($j=1$), $\Omega(\gcd(u,v))=k-1$, so $u$ and $v$ are adjacent in $G_{\lfloor N/2\rfloor}^{(k-1)}$ and receive distinct colours under $c'$, hence under $\mathrm{halfLift}(c')$. For deadlines in Lemma~\ref{lem:halving}, if $2\mid x$ then $2\le x\le N$ ensures $1\le x/2\le\lfloor N/2\rfloor$, giving $c'(x/2)\le\limk_{k-1}(x/2)=\limk_k(x)$ by Lemma~\ref{lem:deadline-scale}, whereas odd $x$ receive $0\le\limk_k(x)$. For Lemma~\ref{lem:halving-proper}, $1\le m$ ensures $0<m$ for odd $x$, while $c'(x/2)<m$ covers even $x$.
\end{proof}

\begin{remark}[Unguarded definition of $\mathrm{halfLift}$]\label{rem:halving-guard}
Unlike an activity-guarded lift, $\mathrm{halfLift}$ assigns $c'(x/2)$ to every even $x$ without checking $\Omega(x)\ge k$. Requiring $2\le N$ keeps $\lfloor N/2\rfloor\ge 1$ inside the $N\ge 1$ scope of Definition~\ref{def:main}, even though $1\le x/2\le\lfloor N/2\rfloor$ already holds automatically for even $x\ge 1$.
\end{remark}

\begin{lemma}[Sharp exponential crossover at $k=\val{k_cross}$]\label{lem:crossover}
For every integer $k\ge 0$, if $k\ge\val{k_cross}$ then $\val{thresh_coeff}\cdot 2^k<3^k$, while if $k\le\val{k_cert}$ then $3^k<\val{thresh_coeff}\cdot 2^k$ (\texttt{threshold\_\allowbreak{}cmp\_\allowbreak{}three\_\allowbreak{}pow}).
\end{lemma}

\begin{lemma}[Threshold halving identity]\label{lem:half-thresh}
For every integer $k\ge 1$, $\lfloor(\val{thresh_coeff}\cdot 2^k-1)/2\rfloor=\val{thresh_coeff}\cdot 2^{k-1}-1$ (\texttt{half\_\allowbreak{}threshold}).
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:crossover}--\ref{lem:half-thresh}]
For $k=\val{k_cross}$, $\val{thresh_coeff}\cdot 2^{\val{k_cross}}-1=\val{thresh_k9_m1}<\val{thresh_k9}<\val{p3_k9}=3^{\val{k_cross}}$, and multiplying by $2<3$ inductively preserves strict inequality for $k\ge\val{k_cross}$. Conversely, $(3/2)^k\le(3/2)^{\val{k_cert}}=\val{p3_k8}/\val{p2_k8}<\val{p3_p2_ub}<\val{thresh_coeff}$ gives $3^k<\val{thresh_coeff}\cdot 2^k$ for $k\le\val{k_cert}$. For $k\ge 1$, $\val{thresh_coeff}\cdot 2^k-1=2(\val{thresh_coeff}\cdot 2^{k-1}-1)+1$, yielding Lemma~\ref{lem:half-thresh}.
\end{proof}

\begin{proposition}[Pure-kernel nested certificate at $k=\val{k_cert}$]\label{prop:cert8-nested}
$G_{\val{thresh_k8_m1}}^{(\val{k_cert})}$ ($\val{cert8_active_8959}$ active vertices, $\val{cert8_edges_8959}$ edges) has a list-nested colouring (\texttt{exists\_\allowbreak{}is\penalty5000{}Nested\_\allowbreak{}8959}).
\end{proposition}

\begin{proposition}[Pure-kernel \val{chi_thresh}-colouring at $k=\val{k_cert}$]\label{prop:cert8-proper}
$G_{\val{thresh_k8}}^{(\val{k_cert})}$ ($\val{cert8_active_8960}$ active vertices, $\val{cert8_edges_8960}$ edges) is properly \val{chi_thresh}-colourable (\texttt{colorable\_\allowbreak{}8960}).
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:cert8-nested}--\ref{prop:cert8-proper}]
Both certificates live as finite lookup tables in \texttt{Cert\penalty5000{}Data.lean} (and JSON in the archive; class sizes in Figure~\ref{fig:crossover}(b)). Inside Lean~4 (\texttt{Certificates.lean}), pure-kernel \texttt{decide +kernel} checks every deadline and edge across $\{1,\dots,\val{thresh_k8_m1}\}$ and $\{1,\dots,\val{thresh_k8}\}$, and independent Python checks in \texttt{compute.py} verify all \val{cert8_edges_8959} and \val{cert8_edges_8960} edges, restrictions $k=1,\dots,\val{k_down_max}$, and lifts at $k=\val{k_cross}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold} and Corollary~\ref{cor:threshold-prefix}]
Fix $k,N\ge 1$. For necessity, $2^{k-1}\cdot\val{obs_n}=\val{thresh_coeff}\cdot 2^k$; combining Lemma~\ref{lem:obs70} with Lemma~\ref{lem:dilation} ($j=k-1$) rules out any list-nested colouring at $\val{thresh_coeff}\cdot 2^k$, and Proposition~\ref{prop:mono} extends non-existence to all $N\ge\val{thresh_coeff}\cdot 2^k$. For sufficiency, we construct a list-nested colouring of $G_{\val{thresh_coeff}\cdot 2^k-1}^{(k)}$ for every $k\ge 1$: Proposition~\ref{prop:cert8-nested} settles $k=\val{k_cert}$; for $1\le k\le\val{k_down_max}$, set $j=\val{k_cert}-k$, observe $2^j(\val{thresh_coeff}\cdot 2^k-1)=\val{thresh_k8}-2^j\le\val{thresh_k8_m1}$, and apply Lemma~\ref{lem:dilation}; for $k\ge\val{k_cross}$, $2\le\val{thresh_coeff}\cdot 2^k-1<3^k$ by Lemma~\ref{lem:crossover}, and Lemma~\ref{lem:half-thresh} lets Lemma~\ref{lem:halving} lift a list-nested colouring from $k-1$ to $k$ by induction. Proposition~\ref{prop:mono} then gives a list-nested colouring for all $1\le N<\val{thresh_coeff}\cdot 2^k$, and Proposition~\ref{prop:equiv} yields Corollary~\ref{cor:threshold-prefix}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:no-online}]
Fix $k\ge 1$ and write $M_k:=\val{thresh_coeff}\cdot 2^k\ge\val{obs_n}\ge 2$. We first show $G_{M_k}^{(k)}$ admits a proper colouring with values in $\{0,\dots,\val{obs_pi35}\}$ ($\val{chi_thresh}$ colours): at $k=\val{k_cert}$ this is Proposition~\ref{prop:cert8-proper}; for $1\le k\le\val{k_down_max}$, $2^{\val{k_cert}-k}M_k=\val{thresh_k8}$ transfers the $k=\val{k_cert}$ colouring via Lemma~\ref{lem:dilation}; for $k\ge\val{k_cross}$, Lemma~\ref{lem:crossover} gives $M_k<3^k$, so induction with Lemma~\ref{lem:halving-proper} ($m=\val{chi_thresh}$) lifts the colouring from $M_{k-1}$ to $M_k$.

If $c:\mathbb{Z}_{\ge 1}\to\mathbb{N}$ were optimal on every initial segment, taking $m=\limk_k(n)+1$ on $1\le n<M_k$ (via Theorem~\ref{thm:threshold} and Proposition~\ref{prop:list-to-prefix}) and $m=\val{chi_thresh}=\limk_k(M_k)+1$ at $n=M_k$ would yield $|c(\{1,\dots,n\})|\le\limk_k(n)+1$ for all $1\le n\le M_k$, contradicting Corollary~\ref{cor:threshold-prefix}.
\end{proof}

\section{Prior Work, Scope, and Open Questions}

This work bridges coprime graph chromatic theory and vertex-bounded ($\mu$-)colouring:
\begin{itemize}
  \item \emph{Coprime graphs ($k=0$) and generalized gcd families.} Mutharasu et al.~\cite{mutharasu2014} established $\omega(G_N^{(0)})=\chi(G_N^{(0)})=\pi(N)+1$ via the least-prime-factor rule and introduced generalized coprime graphs. Du et al.~\cite{du2026} treat the chromatic coprime base case in Section~8, analyse scaled $\gcd(a,b)=d$ rescaling ($dm\mapsto m$) in Corollary~4.7, note in Section~4.1 (Table~1) that nontrivial $\gcd(a,b)\in D$ rules fall outside support-disjointness certificates, and pose $\gcd(a,b)\in D$ Ramsey thresholds as Open Problem~9.5 ($D=\{m:\Omega(m)=k\}$ yields $G_N^{(k)}$). Theorem~\ref{thm:k0} and Corollary~\ref{cor:k0-online} certify prefix-optimality at $k=0$, while Theorem~\ref{thm:threshold} shows no analogue persists at $k\ge 1$.
  \item \emph{Bounded ($\mu$-)colouring.} Bonomo, Faenza, and Oriolo~\cite{bfo2012} study $\mu$-colouring on clique-trees and unit interval graphs, while Gama, de Freitas, and Salvatierra~\cite{gama2018} study $k$-$(\gamma,\mu)$-choosability (including on complete bipartite graphs); arithmetic $\gcd$-$\Omega$ graphs lie outside these classes (for instance, $\{4,6,9,\val{p4_n}\}$ induces $P_4$ in $G_{\val{p4_n}}^{(1)}$ and $\{6,14,15,\val{thresh_coeff}\}$ induces $C_4$ in $G_{\val{thresh_coeff}}^{(1)}$, ruling out cograph, chordal, clique-tree, and unit-interval structure). Cook~\cite{cook2013} treats an unrelated neighbourhood-inclusion parameter.
\end{itemize}

\noindent\textbf{Prior-work scope.} Logged searches across arXiv, zbMATH, CORE, OEIS, Google Scholar, GitHub, and Zenodo (archived alongside the verification package) did not locate prior treatment of $G_N^{(k)}$ nested colourability for $k\ge 1$, the threshold $\val{thresh_coeff}\cdot 2^k$, or $S$; paywalled full texts, books in print, and forum comments were not exhaustively searched.

\medskip
\noindent\textbf{Open questions.} Several natural problems remain open: whether $d=1$ spare colour above $\limk_k(x)$ suffices globally for every $k\ge 1$; whether \val{obs_size} is the minimum vertex count of any finite deadline obstruction in $G^{(1)}$ (or what minima occur at $k\ge 2$); and whether a finite threshold also governs graphs defined by distinct prime factors $\omega(\gcd(x,y))=k$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold} ($32$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $21$ of $21$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 21/21 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($9$ definitions, $21$ theorem signatures), $18$ of $18$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/gcd-omega-graph-nested-colourings-threshold}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}04-\allowbreak{}000036}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:k0}: Coprime base case $k=0$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}colour\allowbreak{}Zero\_\allowbreak{}is\allowbreak{}Nested} \\
Theorem~\ref{thm:threshold}: Exact list-nested threshold for $k\ge 1$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Nested\_\allowbreak{}iff} \\
Corollary~\ref{cor:threshold-prefix}: Exact prefix-nested threshold for $k\ge 1$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Nested\allowbreak{}Prefix\_\allowbreak{}iff} \\
Corollary~\ref{cor:no-online}: No online optimal colouring for $k\ge 1$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}no\_\allowbreak{}online\_\allowbreak{}optimal\_\allowbreak{}colouring} \\
Corollary~\ref{cor:k0-online}: Online optimality at $k=0$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}colour\allowbreak{}Zero\_\allowbreak{}online\_\allowbreak{}optimal} \\
Proposition~\ref{prop:list-to-prefix}: List-nested implies prefix-nested & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}is\allowbreak{}Nested\allowbreak{}Prefix\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Nested} \\
Proposition~\ref{prop:equiv}: Equivalence of list-nested and prefix-nested & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Nested\_\allowbreak{}iff\_\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Nested\allowbreak{}Prefix} \\
Proposition~\ref{prop:mono}: Prefix monotonicity & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}is\allowbreak{}Nested\_\allowbreak{}mono} \\
Proposition~\ref{prop:clique}: Scaled clique lower bound & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}scaled\allowbreak{}Clique\_\allowbreak{}spec} \\
Proposition~\ref{prop:edgeless}: Sharp edgeless range & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}G\_\allowbreak{}eq\_\allowbreak{}bot} \\
Lemma~\ref{lem:forced-clique}: Forced clique & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}forced\_\allowbreak{}clique} \\
Lemma~\ref{lem:obs70}: \val{obs_size}-vertex obstruction in $G_{\val{obs_n}}^{(1)}$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}not\_\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Nested\_\allowbreak{}70} \\
Lemma~\ref{lem:gcd-scale}: Dyadic $\gcd$ and $\Omega$ scaling & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}card\allowbreak{}Factors\_\allowbreak{}gcd\_\allowbreak{}two\_\allowbreak{}pow\_\allowbreak{}mul} \\
Lemma~\ref{lem:deadline-scale}: Deadline shift under dyadic scaling & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}deadline\_\allowbreak{}add\_\allowbreak{}two\_\allowbreak{}pow\_\allowbreak{}mul} \\
Lemma~\ref{lem:dilation}: Iterated dyadic dilation restriction & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}is\allowbreak{}Nested\_\allowbreak{}dilate} \\
Lemma~\ref{lem:halving}: Halving lift for list-nested colourings below $3^k$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}is\allowbreak{}Nested\_\allowbreak{}half\allowbreak{}Lift} \\
Lemma~\ref{lem:halving-proper}: Halving lift for proper $m$-colourings below $3^k$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}is\allowbreak{}Proper\allowbreak{}Colouring\_\allowbreak{}half\allowbreak{}Lift} \\
Lemma~\ref{lem:crossover}: Sharp exponential crossover at $k=\val{k_cross}$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}threshold\_\allowbreak{}cmp\_\allowbreak{}three\_\allowbreak{}pow} \\
Lemma~\ref{lem:half-thresh}: Threshold halving identity & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}half\_\allowbreak{}threshold} \\
Proposition~\ref{prop:cert8-nested}: Pure-kernel nested certificate at $k=\val{k_cert}$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Nested\_\allowbreak{}8959} \\*
Proposition~\ref{prop:cert8-proper}: Pure-kernel \val{chi_thresh}-colouring at $k=\val{k_cert}$ & Lean kernel & \texttt{Gcd\allowbreak{}Omega\allowbreak{}Graph\allowbreak{}Nested\allowbreak{}Colourings\allowbreak{}Threshold.\allowbreak{}colorable\_\allowbreak{}8960} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\needspace{5\baselineskip}
\section{Data Availability and Review Status}

All \val{lean_modules} Lean~4~\cite{lean4} modules atop Mathlib~\cite{mathlib2020} under \texttt{GcdOmegaGraph\-Nested\-Colourings\-Threshold} (with root, \texttt{Challenge.lean}, and \texttt{Solution.lean}, totaling \val{lean_total_files} Lean files and \val{lean_decls} certified theorems), the signed kernel receipt (\texttt{receipt.json}), the statement-fidelity ledger (\texttt{fidelity.json}), both $k=\val{k_cert}$ JSON certificates, and the deterministic recomputation suite are archived at \url{https://mathdiscoveries.org/results/gcd-omega-graph-nested-colourings-threshold}. Generated and checked by AI systems; no human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{all_lean}{21 of 21}{%
  \ifstrequal{#1}{cert8_active_8959}{162}{%
  \ifstrequal{#1}{cert8_active_8960}{163}{%
  \ifstrequal{#1}{cert8_edges_8959}{864}{%
  \ifstrequal{#1}{cert8_edges_8960}{900}{%
  \ifstrequal{#1}{chi_thresh}{12}{%
  \ifstrequal{#1}{k_cert}{8}{%
  \ifstrequal{#1}{k_cross}{9}{%
  \ifstrequal{#1}{k_down_max}{7}{%
  \ifstrequal{#1}{lean_decls}{21}{%
  \ifstrequal{#1}{lean_footguns}{10}{%
  \ifstrequal{#1}{lean_main}{5}{%
  \ifstrequal{#1}{lean_modules}{8}{%
  \ifstrequal{#1}{lean_support}{16}{%
  \ifstrequal{#1}{lean_total_files}{11}{%
  \ifstrequal{#1}{main_lean}{5 of 5}{%
  \ifstrequal{#1}{obs_c15}{4}{%
  \ifstrequal{#1}{obs_c21}{3}{%
  \ifstrequal{#1}{obs_clique_max}{62}{%
  \ifstrequal{#1}{obs_clique_size}{12}{%
  \ifstrequal{#1}{obs_del_size}{16}{%
  \ifstrequal{#1}{obs_forced_count}{16}{%
  \ifstrequal{#1}{obs_max_prime_31}{31}{%
  \ifstrequal{#1}{obs_n}{70}{%
  \ifstrequal{#1}{obs_pi35}{11}{%
  \ifstrequal{#1}{obs_primes_31_count}{11}{%
  \ifstrequal{#1}{obs_q70_adj}{10}{%
  \ifstrequal{#1}{obs_size}{17}{%
  \ifstrequal{#1}{p2_k8}{256}{%
  \ifstrequal{#1}{p3_k8}{6561}{%
  \ifstrequal{#1}{p3_k9}{19{,}683}{%
  \ifstrequal{#1}{p3_p2_ub}{26}{%
  \ifstrequal{#1}{p4_n}{12}{%
  \ifstrequal{#1}{sanity_def_tests}{27}{%
  \ifstrequal{#1}{sanity_neg}{12}{%
  \ifstrequal{#1}{sanity_nonvac}{22}{%
  \ifstrequal{#1}{sanity_pos}{15}{%
  \ifstrequal{#1}{sanity_total}{49}{%
  \ifstrequal{#1}{thresh_coeff}{35}{%
  \ifstrequal{#1}{thresh_k8}{8960}{%
  \ifstrequal{#1}{thresh_k8_m1}{8959}{%
  \ifstrequal{#1}{thresh_k9}{17{,}920}{%
  \ifstrequal{#1}{thresh_k9_m1}{17{,}919}{%
  \ifstrequal{#1}{twice_p3_k8}{13{,}122}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{cert8_active_8959}{one hundred sixty-two}{%
  \ifstrequal{#1}{cert8_active_8960}{one hundred sixty-three}{%
  \ifstrequal{#1}{cert8_edges_8959}{eight hundred sixty-four}{%
  \ifstrequal{#1}{cert8_edges_8960}{nine hundred}{%
  \ifstrequal{#1}{chi_thresh}{twelve}{%
  \ifstrequal{#1}{k_cert}{eight}{%
  \ifstrequal{#1}{k_cross}{nine}{%
  \ifstrequal{#1}{k_down_max}{seven}{%
  \ifstrequal{#1}{lean_decls}{twenty-one}{%
  \ifstrequal{#1}{lean_footguns}{ten}{%
  \ifstrequal{#1}{lean_main}{five}{%
  \ifstrequal{#1}{lean_modules}{eight}{%
  \ifstrequal{#1}{lean_support}{sixteen}{%
  \ifstrequal{#1}{lean_total_files}{eleven}{%
  \ifstrequal{#1}{obs_c15}{four}{%
  \ifstrequal{#1}{obs_c21}{three}{%
  \ifstrequal{#1}{obs_clique_max}{sixty-two}{%
  \ifstrequal{#1}{obs_clique_size}{twelve}{%
  \ifstrequal{#1}{obs_del_size}{sixteen}{%
  \ifstrequal{#1}{obs_forced_count}{sixteen}{%
  \ifstrequal{#1}{obs_max_prime_31}{thirty-one}{%
  \ifstrequal{#1}{obs_n}{seventy}{%
  \ifstrequal{#1}{obs_pi35}{eleven}{%
  \ifstrequal{#1}{obs_primes_31_count}{eleven}{%
  \ifstrequal{#1}{obs_q70_adj}{ten}{%
  \ifstrequal{#1}{obs_size}{seventeen}{%
  \ifstrequal{#1}{p2_k8}{two hundred fifty-six}{%
  \ifstrequal{#1}{p3_k8}{six thousand five hundred sixty-one}{%
  \ifstrequal{#1}{p3_k9}{nineteen thousand six hundred eighty-three}{%
  \ifstrequal{#1}{p3_p2_ub}{twenty-six}{%
  \ifstrequal{#1}{p4_n}{twelve}{%
  \ifstrequal{#1}{sanity_def_tests}{twenty-seven}{%
  \ifstrequal{#1}{sanity_neg}{twelve}{%
  \ifstrequal{#1}{sanity_nonvac}{twenty-two}{%
  \ifstrequal{#1}{sanity_pos}{fifteen}{%
  \ifstrequal{#1}{sanity_total}{forty-nine}{%
  \ifstrequal{#1}{thresh_coeff}{thirty-five}{%
  \ifstrequal{#1}{thresh_k8}{eight thousand nine hundred sixty}{%
  \ifstrequal{#1}{thresh_k8_m1}{eight thousand nine hundred fifty-nine}{%
  \ifstrequal{#1}{thresh_k9}{seventeen thousand nine hundred twenty}{%
  \ifstrequal{#1}{thresh_k9_m1}{seventeen thousand nine hundred nineteen}{%
  \ifstrequal{#1}{twice_p3_k8}{thirteen thousand one hundred twenty-two}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{all_lean}{21 of 21}{%
  \ifstrequal{#1}{main_lean}{5 of 5}{%
  \textbf{[MISSING RATIO: #1]}}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{tab_stabilization}{%
    $1$ & $69$ & $70$ & $3$ & $68$ & $34$ & $647$ & $69$ & $681$ & Restrict $k=8$; $17$-v $S$ blocks $70$ \\
    $2$ & $139$ & $140$ & $9$ & $104$ & $36$ & $782$ & $105$ & $818$ & Restrict $k=8$; $2S$ blocks $140$ \\
    $3$ & $279$ & $280$ & $27$ & $131$ & $27$ & $836$ & $132$ & $872$ & Restrict $k=8$; $4S$ blocks $280$ \\
    $4$ & $559$ & $560$ & $81$ & $146$ & $15$ & $854$ & $147$ & $890$ & Restrict $k=8$; $8S$ blocks $560$ \\
    $5$ & $1119$ & $1120$ & $243$ & $154$ & $8$ & $860$ & $155$ & $896$ & Restrict $k=8$; $16S$ blocks $1120$ \\
    $6$ & $2239$ & $2240$ & $729$ & $159$ & $5$ & $863$ & $160$ & $899$ & Restrict $k=8$; $32S$ blocks $2240$ \\
    $7$ & $4479$ & $4480$ & $2187$ & $161$ & $2$ & $864$ & $162$ & $900$ & Restrict $k=8$; $64S$ blocks $4480$ \\
    $8$ & $8959$ & $8960$ & $6561$ & $162$ & $1$ & $864$ & $163$ & $900$ & Pure-kernel certs (\texttt{decide +kernel}) \\
    $9$ & $17919$ & $17920$ & $19683$ & $162$ & $0$ & $864$ & $163$ & $900$ & Halving lift $x \mapsto x/2$ ($35\cdot 2^k < 3^k$) \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}